\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage{tikz}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newcommand{\PaperTitle}{Joint algebraic independence of rounded-power products and logarithmic tails}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 31 December 2026}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\kk}{\overline{\Q}}
\newcommand{\PP}{\mathcal P}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\linkup}[2]{\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/#1}{#2}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For $\gamma=(3+\sqrt5)/2$ and integers $m\ge1$ put
$M_m=\prod_{j\ge0}(\lfloor\gamma^{m5^j}\rfloor/\gamma^{m5^j})$.
For at least one of $m=1,5$, the numbers
$\pi,\log\gamma,\log5,M_m,\log M_m$ are algebraically independent
over $\kk$. More generally, keep all $M_d$ with $5\nmid d$.
We can omit at most one real logarithm from each row $(\log M_{d5^r})_{r\ge0}$
so that the remaining logarithms and all these products are jointly algebraically
independent even over the field generated over $\kk$ by logarithms
of algebraic units.
All retained logarithms are algebraically independent over the perturbation
field $E$, which contains every $M_m$. For every $N\ge1$, the same
choice of omissions gives independence of those with $d5^{\max(r-1,0)}\ge N$
over $E(\log M_m-\log M_{5m}:1\le m<N)$.
For $s$ distinct rows let $h_r$ be the transcendence degree over $\kk$ of
the field generated by all $2s$ products and logarithms at time $r$,
including any omitted entries. Then $\sum_{r\ge0}(2s-h_r)\le s$.
We use new prime divisors to order the differences before replacing
them by endpoints.
\end{abstract}

\section{One choice for a sequence of fields}\label{sec:main}
Write $k=\kk\subset\C$, $\varphi=(1+\sqrt5)/2$, $\gamma=\varphi^2$,
$\alpha=\gamma^{-1}$ and $\N=\{0,1,\ldots\}$. Put
\[
 B_m=\lfloor\gamma^m\rfloor,\qquad
 a_m=B_m\gamma^{-m},\qquad M_m=\prod_{j\ge0}a_{m5^j}
 \quad (m\ge1).
\]
Can such a product be algebraically independent of its own real
logarithm? We obtain a choice between $M_1$ and $M_5$, even with
three further numbers prescribed. The equation $M_1=a_1M_5$ makes
the two pairs together dependent. Which pair succeeds remains open.

Let $I=\{d\in\N:d\ge1,\ 5\nmid d\}$. Arrange the products and
logarithms in rows, with $d\in I$ and time $r\in\N$, by writing
\[
 X_{d,r}=M_{d5^r},\qquad Y_{d,r}=\log X_{d,r}.
\]
The products in each row are nonzero algebraic multiples of $M_d$.
We keep every representative $M_d$ and ask which of the logarithms
we can adjoin together. Write $K_0=k(M_d:d\in I)$. The larger field
$E$ of \cite[Definition~2.2]{Comp} consists of numbers admitting
certain controlled approximations. Section~\ref{sec:bridge} gives
the criterion we use and proves $K_0\subseteq E$.

\begin{theorem}[Joint tails]\label{thm:joint}
There exist sets $D_d\subseteq\N$ of size at most one, chosen
simultaneously for all $d\in I$, such that
\[
 (M_d)_{d\in I}\quad\text{and}\quad
 (Y_{d,r})_{d\in I,\ r\notin D_d}
\]
together form an algebraically independent indexed family over $k$.
The retained logarithms are algebraically independent over $K_0$ and
even over $E$.
\end{theorem}

\begin{corollary}[Total deficit]\label{cor:time}
For distinct $d_1,\ldots,d_s\in I$ put
$h_r=\trdeg_k k(X_{d_i,r},Y_{d_i,r}:1\le i\le s)$. Then
\[
 \sum_{r\in T}(2s-h_r)\le s\qquad
 \text{for every finite }T\subseteq\N.
\]
Thus $h_r<2s$ for at most $s$ times in all, and some $0\le r\le s$
satisfies $h_r=2s$.
\end{corollary}

\subsection*{Enlarging the field of coefficients}
Write $z_m=\log a_m$. Adding $z_{d5^r}=Y_{d,r}-Y_{d,r+1}$ to the
field creates a relation between two consecutive entries. We will
add the $z_m$ in order, together with many other logarithms. How
far along each row must we go to recover independence?

For $m\ge1$ fix a prime $p_m$ dividing $B_m$ and no earlier $B_j$,
chosen as in Lemma~\ref{lem:prime}. We have $p_1=2$, $p_2=3$ and
$p_m\ge6m-1$ for $m\ge3$. For any nonzero algebraic $x$, take a
number field $D$ containing it and set
\[
 v_p^*(x)=\frac{v_p(N_{D/\Q}(x))}{[D:\Q]},\qquad v_p(p)=1.
\]
Section~\ref{sec:fields} proves that the choice of $D$ is immaterial.
For a set of rows $R\subseteq I$, possibly infinite, put
\[
 J_R=\{d5^r:d\in R,\ r\in\N\},\qquad
 \Lambda=\{\ell\in\C:\exp\ell\in k^\times\}.
\]
For each integer $N\ge1$ define
\begin{align*}
 \Lambda_{R,N}&=\{\ell\in\Lambda:
       v^*_{p_m}(\exp\ell)=0\text{ for every }m\in J_R,\ m\ge N\},\\
 L_{R,N}&=k(\Lambda_{R,N}),\qquad F_{R,N}=E L_{R,N}.
\end{align*}
Only the valuations of the norms enter this test. The field $L_{R,N}$
contains all complex logarithms of algebraic units, $\pi$,
$\log\gamma$, $\log5$ and all $z_j$ with $1\le j<N$. For $N\ge3$
it also contains $\log p$ for every prime $p<6N-1$.

\begin{theorem}[One choice for all thresholds]\label{thm:growing}
Fix $R\subseteq I$. There are sets $D_d\subseteq\N$, $|D_d|\le1$,
for $d\in R$ such that for every $N\ge1$ the logarithms
\[
 \bigl(Y_{d,r}:\ d\in R,\ r\notin D_d,\ b(d,r)\ge N\bigr),
 \qquad b(d,r)=d5^{\max(r-1,0)},
\]
are algebraically independent over $F_{R,N}$. Together with
\emph{all} representatives $(M_e)_{e\in I}$ they are algebraically
independent over $L_{R,N}$.
\end{theorem}

The choice may depend on $R$. For $R=I$ and $N=1$ the threshold
retains every time outside $D_d$, including time zero if it was
kept. The resulting field of coefficients gives a concrete consequence.

\begin{corollary}[Five numbers]\label{cor:five}
For at least one $m\in\{1,5\}$ the numbers
\[
 \pi,\qquad \log\gamma,\qquad \log5,\qquad M_m,\qquad \log M_m
\]
are algebraically independent over $k$. The same $m$ works when the
last two entries are replaced by $uM_m$ and $\lambda$, for every
algebraic unit $u$ and every $\lambda\in\C$ with $\exp\lambda=uM_m$.
Each assertion concerns one five-tuple.
\end{corollary}

\subsection*{Two sources of independence}
For the representatives alone we give a direct Mahler argument in
Section~\ref{sec:values}. In the general theory, Nishioka's theorem
\cite[Theorem~1.1]{Ni} compares the transcendence degrees of functions
in a Mahler system and their values at a regular algebraic point
in the punctured unit disk. The diagonal multipliers here are
$1-z^d+z^{2d}$. Each is nonzero along the entire orbit of $\alpha$,
the regularity condition on the system. Our proof uses a single
polynomial obstruction for both the functions and their finite
truncations. A finite shift improves the order of approximation
while leaving the length of the truncations in the quadratic norm
estimate unchanged.

For the logarithms we use the curve-period field $\PP$ of \cite{Per}.
It is generated over $k$ by iterated integrals along piecewise $C^1$
paths with algebraic endpoints. Both the smooth affine curves and the
regular one-forms on them are defined over $k$. We use two inputs.
\begin{itemize}
\item[(L)] A rationally linearly independent family of complex numbers
with algebraic exponentials is algebraically independent over $k$
\cite{Log}. All logarithms with algebraic exponentials belong to
$\PP$ \cite{Per}.
\item[(S)] Multiplication gives an injection $\PP\otimes_k E\to\C$
\cite[Theorem~5.2]{Comp}. Its restriction to $\PP\otimes_k K_0$
suffices for the joint conclusion over $k$ in Theorem~\ref{thm:joint}.
The assertion over $E$ and the growing fields use the full injection.
\end{itemize}
The exponential of $Y_{d,r}$ is transcendental by
Theorem~\ref{thm:value} and \eqref{eq:tail}. To use (L) we pass
to adjacent differences, whose exponentials are algebraic.
A new prime divisor for each $B_m$ orders these differences and
allows us to recover the fields $F_{R,N}$ by adjoining successive
differences. In the opposite order we replace differences by endpoints,
working on finite sets before applying compactness.
Figure~\ref{fig:proof} shows how the two arguments meet.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,>=stealth,
  groupbox/.style={draw=ink,align=center,inner sep=2mm,text width=39mm},
  proofarrow/.style={->,draw=ink,semithick}]
 \node[groupbox] (finite) at (0,0) {Finite shifts\\and a quadratic norm};
 \node[groupbox] (reps) at (53,0) {$(M_d)_{d\in I}$ independent\\over $k$, then $L_{R,N}$};
 \node[groupbox] (primes) at (0,-25) {A new prime $p_m$\\for every $B_m$};
 \node[groupbox] (diff) at (53,-25) {Differences $(z_m)_{m\in J_R}$\\ordered by $m$};
 \node[groupbox] (retain) at (106,-25) {Selected logarithms\\independent over $F_{R,N}$};
 \node[groupbox,fill=ink!6] (joint) at (106,0) {Joint independence\\over $L_{R,N}$};
 \draw[proofarrow] (finite) -- (reps);
 \node (separate) at (53,15) {Separation (S)};
 \draw[proofarrow] (separate) -- (reps);
 \draw[proofarrow] (reps) -- (joint);
 \draw[proofarrow] (primes) -- (diff);
 \draw[proofarrow] (diff) -- (retain);
 \draw[proofarrow] (retain) -- (joint);
 \node[align=center] (inputs) at (53,-43) {Logarithms and separation, (L) and (S)};
 \draw[proofarrow] (inputs) -- (diff);
\end{tikzpicture}
\caption{Read each row from the left. Separation (S) extends
independence of the representatives to the logarithmic coefficient
fields. In the lower row, (L) and (S) give independence of
$(z_m)_{m\in J_R}$ over $F_{R,1}$. Ordered selection then gives the indicated
logarithms at every threshold $N$ with the same omissions.}
\label{fig:proof}
\end{figure}

For related uses of large coefficient fields, Krisman
\cite[Theorem~1.1]{Krisman} treats lacunary series over curve periods
under a subspace theorem hypothesis. Long \cite[Theorem~1]{Long}
proves linear disjointness over $k$ of the fields generated by one-variable Mahler values
and by values of broad Siegel $E$-functions.
Our $E$ denotes the perturbation field. Here the additional issue is
to adjoin the logarithms of the very products under consideration.

\section{Products and the perturbation field}
\label{sec:bridge}
The two roots $\gamma,\alpha$ of $T^2-3T+1$ are inverse algebraic
integers, with $0<\alpha<1<\gamma$. Their power sums $T_m=\gamma^m+\alpha^m$ are
integers since $T_0=2$, $T_1=3$ and $T_{m+2}=3T_{m+1}-T_m$.
For $m>0$ we have $0<\alpha^m<1$, so
\[
 B_m=T_m-1,\qquad a_m=p(\alpha^m),\qquad p(z)=1-z+z^2.
\]
This trace calculation is also used for rounded golden-ratio powers
in \cite{RPH}. Here we need estimates for entire tails.
The factors are algebraic, $0<a_m<1$, and $1-a_m\le\alpha^m$.
Since the integers $m5^j$ increase strictly, the deficits
$1-a_{m5^j}$ are summable by comparison with the geometric series.
Thus $\sum_j|\log a_{m5^j}|$ converges by the estimate
$\log(1+x)=O(x)$ near zero. In particular each product converges
to a positive real number. Write
\[
 A_{m,n}=\prod_{j<n}a_{m5^j}.
\]
Splitting the product gives $M_m=A_{m,n}M_{m5^n}$, including
$A_{m,0}=1$. Taking $n=r$ and then taking one further step gives
\begin{equation}\label{eq:tail}
 X_{d,r}=M_d\prod_{j<r}a_{d5^j}^{-1},
 \qquad Y_{d,r}-Y_{d,r+1}=\log a_{d5^r}.
\end{equation}

\begin{lemma}\label{lem:cut}
For all $m\ge1$ and $n\ge0$,
\[
 1-\alpha^m\le M_m\le1,\qquad |A_{m,n}-M_m|\le\alpha^{m5^n}.
\]
\end{lemma}
\begin{proof}
First bound $A_{m,n}$ below by $1-\alpha^m$, by induction on $n$
simultaneously for all $m$. The empty product suffices at $n=0$.
At the next step use
\[
 A_{m,n+1}=a_m A_{5m,n}
 \ge a_m(1-\alpha^{5m})\ge a_m-\alpha^{2m}=1-\alpha^m.
\]
Passing to the limit proves the first assertion. The difference in
the second assertion is $A_{m,n}(1-M_{m5^n})$ with $0<A_{m,n}\le1$.
\end{proof}

Here is a sufficient condition for a complex number $x$ to belong
to the perturbation field $E$ of \cite[Definition~2.2]{Comp}. Fix a Galois number
field $F\subset\C$, a constant $C>0$ and a degree bound $D$.
For each $0<\sigma\le1$ and $A\ge1$, suppose that there is a single
$P\in F[Y,Z]$ with $\deg_Y P\le D$ such that for every sufficiently
large integer $N$ we can find $y\in F$ and a unit
$z\in\mathcal O_F^\times$ of its ring of integers with
\[
 |x-P(y,z)|\le e^{-AN},\qquad h(y)\le C\sigma N,\qquad
 h(z)=O_{\sigma,A}(N),
\]
where $h$ denotes the absolute logarithmic height.
These data give membership in $E$ by taking denominator one and
using the unit condition with no finite primes inverted.

\begin{lemma}\label{lem:orbit}
Every $M_m$ with $m\ge1$ belongs to $E$. One variable of each kind
and degree one in $y$ suffice.
\end{lemma}
\begin{proof}
Fix the splitting field of the minimal polynomial of $\alpha$.
The height inequalities for a sum and a product give, for $b\ge1$,
\[
 h(p(\alpha^b))\le 2\log 2 + 3b\,h(\alpha)\le cb,
 \qquad c=2\log 2+3h(\alpha).
\]
Take $C=5c$. After $\sigma,A$ are given, choose $t\in\N$ so that
$\sigma 5^t(-\log\alpha)>A$. For $\sigma N\ge m$ take the least
$j\ge0$ with $b=m5^j\ge\sigma N$. Then $b\le5\sigma N$. Use
\[
 y=A_{m,j},\qquad z=\alpha^b,\qquad
 P(y,z)=y\prod_{i<t}p(z^{5^i}).
\]
Here $h(y)\le c\sum_{i<j}m5^i\le cb\le C\sigma N$ and
$h(z)=b h(\alpha)\le5\sigma N h(\alpha)$. The unit $z$ supplies all
$t$ intermediate factors by taking powers. The polynomial gives
$A_{m,j+t}$ exactly. Lemma~\ref{lem:cut} bounds its error by
$\alpha^{b5^t}\le e^{-AN}$.
\end{proof}

In particular $K_0\subseteq E$. The separation theorem
\cite[Theorem~5.2]{Comp}, applied to the curve-period field, gives
(S). Restricting the right factor to $K_0$ gives linear disjointness
of $\PP$ and $K_0$ over $k$.
\section{Independence of the product values}
\label{sec:values}
Fix distinct $d_1,\ldots,d_s\in I$. For a general criterion for
functional independence using ratios $g(z^5)/g(z)$ of rational
functions, see Nishioka \cite[\S4, Theorem~3(ii)]{Nis}. Here we
need an argument that also works for finite truncations. The step
$t_{n+1}=t_n^5$ on the orbit $t_n=\alpha^{5^n}$ controls both.
We apply the same elimination argument first to finite truncations
and then to the product functions evaluated along this orbit.
In each case distinct monomials satisfy no nontrivial linear relation
with polynomial coefficients on any tail of the orbit.
For the values $M_{d_i}$ we use the
truncations directly, pairing an unusually small algebraic integer
with an explicit bound for its conjugate.

\subsection{The obstruction at roots of unity}
For an exponent vector $e\in\N^s$ set
\[
 Q_e(z)=\prod_{i=1}^s p(z^{d_i})^{e_i}.
\]
Every $Q_e$ has constant coefficient one. A root of $p(z^{d_i})$
has order dividing $6d_i$, since $p$ is the sixth cyclotomic
polynomial. In particular $Q_e$ never vanishes at a root of unity
whose order is divisible by five.

\begin{lemma}\label{lem:rigidity}
For nonzero complex polynomials $A,B$ the identity
\[
 A(z^5)Q_e(z)B(z)=B(z^5)Q_f(z)A(z)
\]
implies $e=f$.
\end{lemma}
\begin{proof}
Divide $A,B$ by their greatest common divisor and subtract the
coordinatewise minimum of $e,f$ from both. This cancels common
polynomial factors on both sides, so we may assume that $A,B$ are
coprime and the supports of $e,f$ are disjoint.

Suppose $A$ vanishes at a root of unity. Pick such a root $\zeta$
of largest order $m$. There exists a fifth root $w$ of $\zeta$ of
order $5m$. Indeed write $\zeta=\exp(2\pi i a/m)$ with $(a,m)=1$,
adding $m$ to $a$ if necessary to make it prime to five, and use
$w=\exp(2\pi i a/(5m))$. At $w$ the left side of the identity
vanishes. Since $B(\zeta)\ne0$ and $Q_f(w)\ne0$, we get $A(w)=0$,
contrary to maximality. The same argument applies to $B$.

If either vector remains nonzero, choose $i$ with $d_i$ maximal
among the $d_j$ for which $e_j$ or $f_j$ is nonzero. At a primitive
root $z$ of order $6d_i$, the factor $p(z^{d_i})$ vanishes, whereas
$p(z^{d_j})\ne0$ for every $d_j<d_i$. Exactly one of $Q_e,Q_f$ vanishes there. All four
evaluations of $A,B$ at $z,z^5$ are nonzero, a contradiction.
\end{proof}

\begin{lemma}\label{lem:sequence}
Let $e$ range over a finite set of distinct exponent vectors.
Suppose $u_e(n)\ne0$ and for a common sequence $q(n)$ we have
\[
 u_e(n+1)q(n)=u_e(n)Q_e(t_n).
\]
If $\sum_e f_e(t_n)u_e(n)=0$ for all sufficiently large $n$, with
$f_e\in\C[z]$, then every $f_e$ is zero.
\end{lemma}
\begin{proof}
Suppose a nontrivial relation exists and choose one with the fewest
nonzero coefficients. A single
term is impossible since the $t_n$ are distinct. Shift by one step
and multiply by $q(n)$ to obtain another relation on the same terms
with coefficients $g_e(z)=f_e(z^5)Q_e(z)$. For any $i$ with $f_i\ne0$,
elimination gives a relation with coefficients $g_e f_i-g_i f_e$
and one fewer possible term. By minimality they all vanish.
Choosing $e\ne i$ with $f_e\ne0$ now contradicts
Lemma~\ref{lem:rigidity} with $A=f_e$, $B=f_i$.
\end{proof}

We need two consequences. First put $U_e(n)=\prod_i A_{d_i,n}^{e_i}$.
Since $U_e(n+1)=U_e(n)Q_e(t_n)$, the lemma applies with $q(n)=1$.
In particular, for polynomials $f_e$ not all zero,
\begin{equation}\label{eq:prefix}
 \sum_e f_e(t_n) U_e(n)\ne0\quad\text{for arbitrarily large }n.
\end{equation}
Second, it gives a functional independence statement.

\begin{lemma}\label{lem:func}
The functions $F_d(z)=\prod_{j\ge0}p(z^{d5^j})$, $d\in I$, are
algebraically independent over $k(z)$. In fact a polynomial relation
with coefficients in $\C[z]$ valid on any punctured disk about zero
in the unit disk is trivial.
\end{lemma}
\begin{proof}
For $|z|<1$ the sum of the absolute deviations from one is bounded
by $2\sum_j |z|^{d5^j}<\infty$. No factor vanishes, so the product
converges to a nonzero value. We have $F_d(0)=1$,
$F_d(t_n)=M_{d5^n}$ and $F_d(z)=p(z^d)F_d(z^5)$.
In a putative relation take $D$ to be the coordinatewise maximum
of the exponents. For $u_e(n)=\prod_i F_{d_i}(t_n)^{e_i}$ we obtain
\[
 u_e(n+1)Q_D(t_n)=u_e(n)Q_{D-e}(t_n).
\]
The vectors $D-e$ are distinct. Since $t_n\to0$ through positive
values, Lemma~\ref{lem:sequence} rules out the relation. For rational
function coefficients multiply by the square of the product of the
denominators. The resulting polynomial coefficients all vanish at
the poles, so the cleared relation holds throughout the punctured disk.
\end{proof}

\subsection{A finite shift and a quadratic norm}
\begin{theorem}\label{thm:value}
The indexed family $(M_d)_{d\in I}$ is algebraically independent over $k$.
\end{theorem}
\begin{proof}
It suffices to prove independence over $\Q$ for any finite family,
since independence is preserved under an algebraic extension of the
ground field. Write $M^e=\prod_i M_{d_i}^{e_i}$.

\emph{A dimension deficit.}
Suppose there is a nonzero relation of total degree $h$ over $\Q$.
For $D\ge h$ let $\mathcal B=\{0,\ldots,D\}^s$ and let $V$ be the
$\Q$-span of the $M^e$ for $e\in\mathcal B$. Multiplying polynomials of
degree at most $D-h$ in each variable by the relation embeds that
polynomial space into the kernel of evaluation on the larger box.
Hence
\[
 \dim_{\Q}V\le (D+1)^s-(D-h+1)^s.
\]
Fix $D$ large enough that $4\dim_{\Q}V<|\mathcal B|$.

\emph{Interpolation with a finite shift.}
Put $w_e=\sum_i d_i e_i$, choose $\ell=1+\max_{e\in\mathcal B}w_e$,
and fix $r$ with $5^r>2\ell$. Define
\[
 S_e(z)=\prod_{b<r}Q_e(z^{5^b}),\quad
 H(z)=\prod_{e\in\mathcal B}S_e(z),\quad
 T_e(z)=\prod_{f\in\mathcal B\setminus\{e\}}S_f(z).
\]
These polynomials have rational coefficients and constant term one.
The point of the shift is the exact identity
$U_e(n)S_e(t_n)=U_e(n+r)$.

Choose integers $c_{ej}$ for $e\in\mathcal B$, $0\le j<\ell$,
not all zero, such that
\[
 P(z)=\sum_{e,j} c_{ej}M^e z^j T_e(z)
 \quad\text{is divisible by }z^{4\ell}.
\]
Indeed the first $4\ell$ coefficients lie in $V$. The associated
linear map has target dimension $4\ell\dim_{\Q}V<\ell|\mathcal B|$.
Clear denominators in a nonzero rational kernel vector.

\emph{Small values on the orbit.}
For $G_n=\sum_{e,j} c_{ej}t_n^j U_e(n)$ we obtain
\[
 H(t_n)G_n-P(t_n)=
 \sum_{e,j}c_{ej}\bigl(U_e(n+r)-M^e\bigr)t_n^j T_e(t_n).
\]
By Lemma~\ref{lem:cut} each factor $A_{d_i,n+r}$ differs from
$M_{d_i}$ by at most $t_n^{d_i5^r}\le t_n^{5^r}=o(t_n^{2\ell})$.
The estimate persists under the fixed finite products and powers
defining $U_e$ by the product difference identity and boundedness.
Thus the displayed sum is $o(t_n^{2\ell})$. As
$P(t_n)=O(t_n^{4\ell})$ and $H(t_n)\to1$,
\begin{equation}\label{eq:small}
 G_n/t_n^{2\ell}\longrightarrow0.
\end{equation}
The shift has improved the approximation without lengthening the
truncations in $G_n$. Thus $r$ may affect the coefficients $c_{ej}$
but will not enter the exponent in the conjugate bound below.
The argument allows $P$ to vanish identically. The coefficient
vector $(c_{ej})$ is nonzero, so \eqref{eq:prefix}, applied to
$f_e(z)=\sum_{j<\ell} c_{ej}z^j$, supplies arbitrarily large $n$
with $G_n\ne0$.

\emph{The norm.}
Each $G_n$ belongs to $\Z[\alpha]$ because $a_m=B_m\alpha^m$.
The conjugation $\alpha\mapsto\gamma$ acts only on finite expressions.
For $u,v\in\Z$,
\[
 (u+v\alpha)(u+v\gamma)=u^2+3uv+v^2.
\]
For $u+v\alpha\ne0$ this integer is nonzero since $\gamma$ is irrational.
Put $N=5^n$ and $b_n=2\sum_{j<n}5^j=(N-1)/2$. As
$a_m'=a_m\gamma^{2m}$, we have $A_{d_i,n}'=A_{d_i,n}\gamma^{d_i b_n}$
and $t_n'=\gamma^N$. Consequently
\[
 G_n'=\sum_{e,j} c_{ej} U_e(n)\gamma^{Nj+b_n w_e},\qquad
 |t_n^{2\ell}G_n'|\le\sum_{e,j}|c_{ej}|.
\]
Here $0<U_e(n)\le1$ and $Nj+b_n w_e\le2\ell N$.
Together with \eqref{eq:small} this gives $G_nG_n'\to0$, impossible
since $|G_nG_n'|\ge1$ whenever $G_n\ne0$.
\end{proof}
\section{A new prime for each factor}\label{sec:primes}
Our primitive divisor problem is related to Carmichael's theorem on
Lucas sequences \cite[Theorem~1]{Yab}. A closer comparison is the real
Lehmer sequence generated by $T^2-\sqrt5\,T+1$, with $(L,M)=(5,1)$
in Durst's notation \cite[p.~437]{Dur}. For its primitive divisors see
\cite[Theorem~5]{Yab} and \cite[Theorem~1.0]{Dur}. The two roots
$\varphi,\varphi^{-1}$ have ratio $\gamma$, the unit whose order we
study below. We give a direct
argument for the shifted power sums $B_m$. For $m\ge3$ we find a prime at
which the quadratic unit has order $6m$. We treat the first two
terms separately.

\begin{lemma}\label{lem:prime}
For each $m\ge1$ we can choose a prime $p_m$ dividing $B_m$ and none
of the $B_j$ with $1\le j<m$. We may take $p_1=2$, $p_2=3$, and
$6m\mid p_m-1$ or $6m\mid p_m+1$ for $m\ge3$.
In particular the $p_m$ are distinct, none equals 5, and
$p_m\ge6m-1$ for $m\ge3$.
\end{lemma}
\begin{proof}
Since $B_1=2$ and $B_2=6$, the primes $2$ and $3$ suffice for the
first two terms. Fix $m\ge3$, put $N=6m$ and write $s=\phi(N)$ for
Euler's totient. In the quadratic order $R=\Z[g]$ with $g^2=3g-1$
the unit $g$ has inverse $3-g$. Under the real embeddings it maps to
$\gamma$ and $\alpha$. In particular $B_j=g^j+g^{-j}-1$ for $j\ge1$.

\emph{An integer of controlled size.}
Since $N>2$ the totient $s$ is even, and the element $C_N=g^{-s/2}\Phi_N(g)$ belongs to $R$.
The reciprocal identity for $\Phi_N$ gives equal values under the two
embeddings. Hence its coefficient of $g$ vanishes and $C_N\in\Z$.
For the lower bound we follow the argument of Yabuta
\cite[Lemma~4]{Yab}. Here $0<\alpha<1/2$ and $N>2$.
M\"obius inversion gives
\[
 C_N=\varphi^s\Phi_N(\alpha)
 =\varphi^s\prod_{j\mid N}(1-\alpha^j)^{\mu(N/j)}
 \ \ge\ \varphi^s (1-\alpha)
      \left(1-\frac{\alpha^2}{1-\alpha}\right)
 =\varphi^s(1-\alpha-\alpha^2).
\]
Indeed replacing all the exponents by one only decreases the product,
and a finite product for $j\ge2$ is bounded below by
$1-\sum_{j\ge2}\alpha^j$.

We have $s\ge6$. For odd $m$ take a prime $q\mid m$, so that
$\phi(6q)\mid s$ and $\phi(6q)\ge6$. For even $m$ take $q\mid m/2$
prime. Then $\phi(12q)\mid s$ and $s\ge\phi(12q)\ge8$.
At $s=6$ the lower bound above equals $4\varphi+2>7$.
As $\varphi>(s+2)/(s+1)$ for $s\ge6$, we obtain
\begin{equation}\label{eq:cyclosize}
 C_N>s+1\ge q\qquad\text{for every prime }q\mid N.
\end{equation}
The last inequality follows from $\phi(q)\mid s$.

\emph{Orders in characteristic $p$.}
For each prime $p\mid C_N$, write $N=p^a l$ with $p\nmid l$.
In an algebraic closure of $\mathbb F_p$, each root $x$ of
$X^2-3X+1$ satisfies $\Phi_N(x)=0$ by evaluation in $R$.
Its order is $l$. For $a=0$ this follows from separability of
$X^N-1$. For $a>0$ reduce the identity
$\Phi_N(X)\Phi_l(X^{p^{a-1}})=\Phi_l(X^{p^a})$ modulo $p$
and cancel to get $\Phi_N=\Phi_l^{p^a-p^{a-1}}$.
Frobenius maps $x$ to $x$ or $x^{-1}$, so $l\mid p-1$ or
$l\mid p+1$. The prime $5$ cannot occur, since the sole root
in characteristic five is $-1$ of order two and $3\mid l$ in that case.

In every remaining characteristic the two roots are distinct.
As $X^l-1$ vanishes at both, its remainder modulo $X^2-3X+1$ has
both coefficients divisible by $p$. Thus
\[
 g^l\equiv1\pmod{pR}.
\]

\emph{Exceptional primes.}
Call a prime divisor of $C_N$ exceptional if it divides $N$.
An odd exceptional prime $p$ is the largest prime factor of $N$,
since all prime factors of $p-1$ and $p+1$ are smaller than $p$.
If $2$ is exceptional, then $3\mid l$ and $l$ divides either $1$ or $3$.
Thus $l=3$, and $N=3\cdot2^a\ge18$ forces $a\ge3$.
Now $3$ cannot be exceptional, since $2^a$ divides neither $2$ nor
$4$. Thus at most one prime is exceptional.

Fix such a prime $p$, and set $w=g^{N/p}=(g^l)^{p^{a-1}}$.
The quotient polynomial $(X^N-1)/(X^{N/p}-1)$ is divisible by
$\Phi_N(X)$, hence $C_N$ divides $\sum_{j=0}^{p-1}w^j$ in $R$.
For odd $p$, including $p=3$, the congruence $w\equiv1\pmod{pR}$
gives
\[
 \sum_{j=0}^{p-1}w^j\equiv p+(w-1)\sum_{j=0}^{p-1}j
 \equiv p\pmod{p^2 R}.
\]
For $p=2$, the element $g^l\equiv1\pmod{2R}$ is raised to an even
power, so $w\equiv1\pmod{4R}$ and the same conclusion holds.
Since $R$ is free over $\Z$ with basis $1,g$, we have $p\notin p^2R$.
This proves $p^2\nmid C_N$.

\emph{A new prime.}
By \eqref{eq:cyclosize} there must be some prime $p\mid C_N$ with
$p\nmid N$. The order of $x$ is now $6m$, so $x^m$ is a primitive
sixth root in characteristic different from two and three.
Consequently $x^m+x^{-m}-1=0$, giving $p\mid B_m$.
Conversely $p\mid B_j$ implies $(x^j)^2-x^j+1=0$ and hence
$x^{6j}=1$. Thus $m\mid j$. Set $p_m=p$. The Frobenius argument
with $l=6m$ gives the divisibility and hence the asserted lower
bound. Distinctness follows from the first occurrence property.
\end{proof}

\begin{lemma}\label{lem:logs}
The numbers $a_m$, $m\ge1$, are multiplicatively independent.
Their real logarithms are linearly independent over $\Q$.
\end{lemma}
\begin{proof}
A finite multiplicative relation with integer exponents would force
a power $\gamma^b$, $b\in\Z$, to be rational. If $b\ne0$ this would
make $\alpha^{|b|}$ a rational algebraic integer strictly between
zero and one. Thus $b=0$ and the same exponents give a multiplicative
relation among the $B_m$. At the largest index with nonzero exponent,
the valuation at the prime of Lemma~\ref{lem:prime} contradicts this
relation. Clear denominators in a rational linear relation among the
logarithms and exponentiate to finish.
\end{proof}

\begin{lemma}\label{lem:diff}
The full family
$(Y_{d,r}-Y_{d,r+1})_{d\in I,\,r\in\N}$ is algebraically independent
over $K_0$ and over $E$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:logs} and (L), the $\log a_m$ are algebraically
independent over $k$, since $\exp(\log a_m)=a_m$ is algebraic.
The same exponential identity puts each logarithm in $\PP$
by \cite{Per}. Their distinct monomials are linearly independent
over $k$ in $\PP$. By linear disjointness the monomials remain
linearly independent over $E$ by (S), and over $K_0$ by its restriction. Finally $d5^r$ determines $r$ by its $5$-adic
valuation and then determines $d$, so \eqref{eq:tail} gives the
assertion with all its labels.
\end{proof}

\section{Choosing the omissions}
\label{sec:choice}
The finite selection problem is related to Rado's theorem on
independent transversals \cite{Rado}. We give a direct exchange
argument for pairs. Its order will matter in
Section~\ref{sec:ordered}.

\begin{lemma}[Independent endpoints]\label{lem:endpoints}
Let $a_i,b_i$ belong to an extension field of $L$, with $i\in H$.
If the indexed family $(a_i-b_i)_{i\in H}$ is algebraically independent
over $L$, one can choose one of $a_i,b_i$ at every index so that the
chosen indexed family is algebraically independent over $L$.
\end{lemma}
\begin{proof}
Start with the full independent family of differences. We can process
any finite set of indices one at a time. At the index $i$ being
processed, let $D$ be the field generated over $L$ by all other
current entries. The difference $a_i-b_i$ is transcendental over $D$,
so at least one of $a_i,b_i$ is transcendental over $D$. Replacing
that difference by this endpoint preserves independence.

In the compact space $\{0,1\}^H$ of choices, impose for each finite
$S\subseteq H$ the condition that the endpoints chosen on $S$ are
independent. This is closed since it depends on finitely many bits.
For finitely many conditions, process their union by the preceding
argument. The finite intersection property now gives a single choice
passing every finite test, as required.
\end{proof}

\begin{lemma}[Omissions on rays]\label{lem:choice}
If the adjacent differences $(y_{i,t}-y_{i,t+1})_{i\in H,t\ge0}$ are
algebraically independent over $L$, one can omit at most one term
per row so that all remaining entries form an algebraically
independent indexed family over $L$.
\end{lemma}
\begin{proof}
Think of $(i,t)$ as a vertex and join it to $(i,t+1)$ by an edge.
Apply Lemma~\ref{lem:endpoints} to the pairs at the ends of all
edges. Two edges cannot select the same vertex, since this would
repeat a value in an independent indexed family.

If $(i,t)$ is missed, the edge from $t$ to $t+1$ in that row must
choose $t+1$. The next edge must choose $t+2$, and induction forces
every subsequent edge to choose its right endpoint. Thus at most one
vertex per row is missed. Omit precisely the missed vertices, leaving
a fully covered row unchanged. The remaining labels reindex the chosen
independent family.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint} and Corollary~\ref{cor:time}]
Apply Lemma~\ref{lem:choice} to the logarithms over $E$, using
Lemma~\ref{lem:diff}. The resulting retained logarithms are also
independent over $K_0\subseteq E$. Collect any polynomial relation
over $k$ on the joint family in monomials in the retained logarithms.
Their coefficients belong to $K_0$ and all vanish by independence over
$K_0$. Theorem~\ref{thm:value} then forces the coefficient polynomials
in the representatives to vanish identically. For joint independence
alone we may start over $K_0$, using just the restriction of (S).

For the specified $s$ rows let $b_r$ count how many omit time $r$.
At this time the $s$ representatives and the $s-b_r$ retained
logarithms form an independent subfamily. Replacing the representatives
by the corresponding $X_{d_i,r}$ is an invertible diagonal scaling
over $k$ by \eqref{eq:tail}. Thus $2s-b_r\le h_r\le 2s$.
In a finite sum over $r$ each row contributes at most one to
$\sum_r b_r$. This proves the deficit bound. Every unsuccessful
time contributes at least one, so some time among $0,\ldots,s$
succeeds. In particular at least one of $(M_1,\log M_1)$ and
$(M_5,\log M_5)$ is independent over $k$.
\end{proof}

\begin{corollary}[Finite support]\label{cor:support}
Fix $s$ distinct rows. For finite sets $S$ of labels in these rows
write $\rho(S)=\trdeg_{K_0}K_0(Y_{d,r}:(d,r)\in S)$.
There is a finite label set $A$ in these rows containing every
minimal dependent set and satisfying
\[
 |S|-\rho(S)\le |A|-\rho(A)\le s
 \qquad\text{for every finite set of labels } S.
\]
Outside $A$ the logarithms are algebraically independent over
$K_0(Y_A)$.
\end{corollary}
\begin{proof}
Restrict the retained logarithms of Theorem~\ref{thm:joint} to the
specified rows. Extend them to a basis $B$ of the algebraic matroid
over $K_0$ on all logarithm labels in those rows, keeping separate
labels for equal values. At most $s$ labels lie outside $B$.

For each such label $i$, take its fundamental circuit, the unique
minimal dependent subset of $B\cup\{i\}$. These circuits are finite because algebraic
dependence is witnessed on finitely many entries. Let $A$ be their
union together with all omitted labels in these rows.

Every label outside $A$ belongs to $B$ and to no fundamental circuit,
so it is a coloop. Indeed deleting it from $B$ leaves a set spanning
all other labels. Consequently no circuit contains it. Its logarithm
is therefore transcendental over the field generated over $K_0$ by all
the other labelled logarithms in these rows. Thus the logarithms
outside $A$ are independent over $K_0(Y_A)$, even if those in $A$
are dependent. For every finite $T$ disjoint from $A$,
$\rho(A\cup T)=\rho(A)+|T|$.

In particular $A$ maximizes the deficiency $|S|-\rho(S)$ among finite
label sets $S$. Adjoining $A$ to $S$ cannot decrease deficiency, while
$A\cup S$ has the same deficiency as $A$ by the rank formula.
The maximum is at most $s$ since removing at most $s$ labels leaves an
independent set. This proof gives no estimate for $|A|$.
\end{proof}

\section{Logarithmic coefficient fields}\label{sec:fields}
We now use the sizes and the order of appearance of the primes in
Lemma~\ref{lem:prime}. We first turn these primes into rational
linear forms on the space of logarithms.

\begin{lemma}[Normalized norm valuations]\label{lem:norm}
For $x\in k^\times$ the number $v_p^*(x)$ is independent of the
containing number field. It is additive on products, agrees with
$v_p$ on $\Q^\times$, and vanishes on algebraic units.
The set $\Lambda$ is a $\Q$-vector space, and
$\ell\mapsto v_p^*(\exp\ell)$ is a rational linear form on it.
For each $\ell$ only finitely many of these forms are nonzero at $\ell$.
\end{lemma}
\begin{proof}
For $D\supseteq\Q(x)$ the norm in $D$ is the norm in $\Q(x)$ raised
to $[D:\Q(x)]$. This factor cancels with the corresponding part of
the degree. Compute in a common field to get additivity, and use
$\Q$ itself for rational numbers. For a unit, the norm and its
inverse are both rational integers, so their valuations vanish.
Each nonzero rational norm has only finitely many primes in its
numerator and denominator.

Exponentiation takes addition to multiplication. For $a/b\in\Q$
with $b>0$, $\exp((a/b)\ell)$ is a $b$-th root of
$(\exp\ell)^a$, hence algebraic if $\ell\in\Lambda$. This proves
the vector space assertion, and the additive forms on this space
are automatically rationally linear.
\end{proof}

\begin{lemma}\label{lem:coefficients}
The fields $L_{R,N}$ increase with $N$, are contained in $\PP$,
and exhaust $k(\Lambda)$. Each contains all complex logarithms of
algebraic units, $\pi,\log\gamma,\log5$, and $z_j$ for $1\le j<N$.
If $N\ge3$, it contains every logarithm of a nonzero algebraic number
whose norm is supported on primes strictly below $6N-1$.
In particular it contains $\log t$ for every positive integer
$t<6N-1$. The same conclusion holds for every logarithm of every
nonzero root of an irreducible polynomial
$c_n X^n+\cdots+c_0\in\Z[X]$ with $\max(|c_n|,|c_0|)<6N-1$.
\end{lemma}
\begin{proof}
Period membership follows from \cite{Per}. Increasing $N$ removes tests.
Since $p_m\to\infty$, each logarithm passes every test beyond
some threshold by Lemma~\ref{lem:norm}. Each element of the generated
field uses only finitely many logarithms.

The same lemma treats units, including $\gamma$ and $-1$.
Thus $i\pi$ belongs to $L_{R,N}$ and $i\in k$ gives $\pi$ as well.
The prime 5 never occurs among the $p_m$. For $m\ge1$ put
$\lambda_m(\ell)=v_{p_m}^*(\exp\ell)$. We have
\[
 \lambda_m(z_j)=v_{p_m}(B_j),\qquad
 \lambda_m(z_j)=0\quad(j<m),\qquad \lambda_m(z_m)>0.
\]
Indeed $a_j=B_j\gamma^{-j}$ and the prime first divides $B_m$
at index $m$. This proves the assertion for $j<N$. Finally
$p_m\ge6m-1\ge6N-1$ for $m\ge N\ge3$, proving the support criterion.
For the last assertion, by Gauss's lemma the minimal polynomial
over $\Q$ is obtained by dividing by $c_n$. Thus the norm in the
simple extension is $(-1)^n c_0/c_n$, and the criterion applies.
\end{proof}

\begin{lemma}[Triangular decomposition]\label{lem:triangular}
For every $R\subseteq I$ and $N\ge1$,
\[
 \Lambda_{R,N}=\Lambda_{R,1}\oplus
      \bigoplus_{\substack{m\in J_R\\m<N}}\Q z_m,\qquad
 \Lambda=\Lambda_{R,1}\oplus\bigoplus_{m\in J_R}\Q z_m .
\]
The family $(z_m)_{m\in J_R}$ is algebraically independent over
$F_{R,1}$, and
\[
 F_{R,N}=F_{R,1}(z_m:m\in J_R,\ m<N),\qquad
 E(\Lambda)=F_{R,1}(z_m:m\in J_R).
\]
All representatives $(M_e)_{e\in I}$ are algebraically independent
over $L_{R,N}$. For the assertions about differences and the
two field identities we may replace $E$ by any intermediate field
$k\subseteq C\subseteq E$.
\end{lemma}
\begin{proof}
In a finite linear relation modulo $\Lambda_{R,1}$ take the largest
$m$ with a nonzero coefficient and apply $\lambda_m$. The diagonal
entry is nonzero and all earlier terms disappear. For spanning,
pass from $\Lambda_{R,n+1}$ to $\Lambda_{R,n}$. If $n\in J_R$,
subtract $\lambda_n(\ell)z_n/\lambda_n(z_n)$ from $\ell$.
Every later zero coordinate stays zero. If $n\notin J_R$ the two
spaces coincide. Finite descent proves the first decomposition
and exhaustion proves the second. Adjoining these spaces gives the
two field identities.

Adjoin the $z_m$, $m\in J_R$, to a rational basis of
$\Lambda_{R,1}$. By the direct sum this extended family is linearly
independent over $\Q$. Input (L) makes it algebraically independent
over $k$ with all entries in $\PP$. As in Lemma~\ref{lem:diff},
(S) preserves this independence over $E$. The basis generates the
same field over $E$ as the whole of $\Lambda_{R,1}$, which proves
the assertion about the $z_m$.

The field identities use only the linear decompositions and
hold with $C$ in place of $E$. Independence descends to
$C L_{R,1}\subseteq F_{R,1}$.

In the other direction, the monomials in the representatives are
linearly independent over $k$ by Theorem~\ref{thm:value} and belong
to $E$ by Lemma~\ref{lem:orbit}. By (S) they remain linearly
independent over $L_{R,N}\subseteq\PP$.
\end{proof}

\paragraph{The strict bound at $N=3$.}\label{ex:seventeen}
Here $6N-1=17$, and Lemma~\ref{lem:coefficients} gives
$\log16\in L_{R,3}$ for every $R$. But $\log17\notin L_{I,3}$.
Indeed the trace recurrence in Section~\ref{sec:bridge} gives
$B_3=17$. By Lemma~\ref{lem:triangular}, $z_3$ is transcendental
over $F_{I,3}=F_{I,1}(z_1,z_2)$. If $\log17$ belonged to $L_{I,3}$,
then $z_3=\log17-3\log\gamma$ would belong to this field as well.

\section{An order on the choices}\label{sec:ordered}
At a threshold $N$ we adjoin the differences numbered below $N$
to the coefficient field and replace the rest by endpoints.
The order of replacement lets us do this for all $N$ at once.

\begin{lemma}[Ordered endpoints]\label{lem:ordered}
Use the notation and assumptions of Lemma~\ref{lem:endpoints}.
Assign each pair a number $m_i\in\N$, allowing ties. There is a
single choice $e_i\in\{a_i,b_i\}$ such that for every $N\in\N$
\[
 (e_i)_{m_i\ge N}\quad\text{is algebraically independent over}\quad
 L(a_i-b_i:m_i<N).
\]
\end{lemma}
\begin{proof}
On a finite set of labels start with the differences and replace
them in decreasing order of their numbers, resolving ties arbitrarily.
Each replacement preserves independence by the argument of
Lemma~\ref{lem:endpoints}. For any $N$, immediately after processing
the numbers at least $N$, the family consists of the final choices
there and the original differences at the smaller numbers. Thus this
mixed family is independent. Further replacements do not change
the choices already made.

For each finite label set and each $N$ impose independence of that
mixed family as a closed condition in $\{0,1\}^H$. Only finitely
many bits enter any one condition. For finitely many conditions,
the argument on the union of the label sets satisfies them all.
Compactness gives one choice. At each $N$ the mixed family is then
independent on all labels, since every relation has finite support.
Moving the smaller differences to the ground field gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growing}]
Number the edge from $(d,r)$ to $(d,r+1)$ by $m=d5^r$. Its
difference is $z_m$ by \eqref{eq:tail}. Apply Lemma~\ref{lem:ordered}
over $F_{R,1}$, using Lemma~\ref{lem:triangular}. At threshold one
the choices on all edges are independent. Thus they hit distinct
vertices and, as in Lemma~\ref{lem:choice}, miss at most one per row.
Take the missed vertices as the omissions.

The only edge meeting $(d,0)$ has number $d$. At $(d,r)$ with
$r>0$ the two possible numbers are $d5^{r-1}$ and $d5^r$.
Their minimum, with the single edge at time zero, is exactly
$b(d,r)$. Hence every retained vertex with $b(d,r)\ge N$ comes
from a chosen edge numbered at least $N$. The field generated over
$F_{R,1}$ by the smaller differences is $F_{R,N}$.
Lemma~\ref{lem:ordered} gives the required independence.

Every representative lies in $E\subseteq F_{R,N}$. By
Lemma~\ref{lem:triangular} the representatives are independent over
$L_{R,N}$. Collecting coefficients in the logarithm variables as
in Theorem~\ref{thm:joint} gives joint independence over $L_{R,N}$.
\end{proof}

We record a refinement for later use. Write
$Z_R=(z_m:m\in J_R)$. If $B\subseteq R$ and the initial values
$(Y_{d,0})_{d\in B}$ are independent over $F_{R,1}(Z_R)$,
we may keep all vertices in each of those rows. Attach one extra
edge with endpoints $Y_{d,0}$ and $0$ to each such row, assigning
it the number $d$. The augmented differences are independent over
$F_{R,1}$. A choice given by Lemma~\ref{lem:ordered} must take
$Y_{d,0}$ on the extra edge, since zero is algebraic. All ordinary
edges in this row must then choose their right endpoints. At each
threshold we adjoin only the \emph{ordinary} differences numbered
below it. The smallest incident number at every
vertex is unchanged, so the proof above still applies.
For the logarithms alone, we may replace $E$ by any field
$k\subseteq C\subseteq E$, with the choice allowed to depend on $C$.

\begin{corollary}\label{cor:single}
With one choice for $R$, for each $d\in R$ and each $r\notin D_d$
the pair $(X_{d,r},Y_{d,r})$ is independent over $L_{R,b(d,r)}$.
For $m=d5^r$ with $r\ge1$ and $m/5\ge3$, this field contains
$\log p$ for every prime $p<6m/5-1$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:growing} at the threshold $b(d,r)$ and replace
$M_d$ by its nonzero algebraic multiple $X_{d,r}$. For $r\ge1$ we have
$b(d,r)=m/5$, so Lemma~\ref{lem:coefficients} applies when $m/5\ge3$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:five}]
We first show that $i\pi,\log\gamma,\log5$ are linearly independent
over $\Q$. Clear denominators and take imaginary parts to remove
the first coefficient. Exponentiation gives $\gamma^b=5^{-c}$
with integers $b,c$. As in Lemma~\ref{lem:logs}, rationality forces
$b=0$, and then $c=0$. Apply (L) and divide the first entry by $i$
to obtain algebraic independence of $\pi,\log\gamma,\log5$ over $k$.

Take $R=I$ and $N=1$ in Theorem~\ref{thm:growing}. In row $d=1$
at least one of times zero and one is retained. For the corresponding
$m\in\{1,5\}$, the pair $(M_m,\log M_m)$ is independent over
$L_{I,1}$, since $M_m$ is a nonzero algebraic multiple of $M_1$.
For every unit and branch as in the statement,
$\exp(\lambda-\log M_m)=u$. Thus $\lambda-\log M_m\in L_{I,1}$
by Lemma~\ref{lem:coefficients}. Scaling the first coordinate by
$u\in k^\times$ and translating the second by this difference
preserve independence over $L_{I,1}$. This field contains the
three independent numbers above, giving the assertion over $k$.
\end{proof}

\section{How many omissions are necessary?}\label{sec:optimal}
Return to the abstract rows $y_{i,r}$ of Lemma~\ref{lem:choice}, now
over a field $F$. Assume throughout this section that all differences
$z_{i,r}=y_{i,r}-y_{i,r+1}$ are algebraically independent over $F$.
For a finite set $A$ of rows let
\[
 Z_A=(z_{i,r}:i\in A,\ r\ge0),\quad
 t_F(A)=\trdeg_{F(Z_A)} F(Z_A,y_{i,0}:i\in A),\quad
 \delta_F(A)=|A|-t_F(A).
\]
The base field $F(Z_A)$ varies with $A$. For a finite set of vertex
labels $T$, write $\rho_F(T)=\trdeg_F F(y_{i,r}:(i,r)\in T)$ and
$\nu_F(T)=|T|-\rho_F(T)$.

\begin{theorem}[Minimum omissions]\label{thm:optimal}
For finitely many rows $R$, the least number of omissions that make
the remaining vertices independent over $F$, subject to at most
one omission per row, equals
\[
 \delta_F(R)=
 \max_{T\subseteq R\times\N,\ T\ \mathrm{finite}}\nu_F(T).
\]
The maximum occurs on a finite initial rectangle.
Let $B\subseteq R$ be any set of $t_F(R)$ rows for which
$(y_{i,0})_{i\in B}$ is algebraically independent over $F(Z_R)$.
The minimum can be attained with every row of $B$ intact.
\end{theorem}
\begin{proof}
The chosen initial values form a transcendence basis, so each initial value is
algebraic over $F(Z_R,y_{i,0}:i\in B)$. Each polynomial witnessing
this uses just finitely many differences in its coefficients.
Take $n$ so all those differences have time less than $n$.
The recurrence $y_{i,r+1}=y_{i,r}-z_{i,r}$ shows that all vertices
in $T_n=R\times\{0,\ldots,n\}$ are algebraic over the field generated
by these first $n$ differences per row and the $|B|$ basis entries.
Thus
\[
 \rho_F(T_n)\le n|R|+|B|,\qquad
 \nu_F(T_n)\ge |R|-|B|=\delta_F(R).
\]
Every choice giving independence must omit at least this many labels
in $T_n$.

Conversely the differences together with the basis entries are
independent over $F$. Attach the extra edges as in the refinement after
Theorem~\ref{thm:growing} in the rows $B$ and apply endpoint selection.
This leaves every row of $B$ intact and costs at most $|R|-|B|$
omissions. For every finite $T$ its nullity is at most the number of
omissions in it, proving the equality and attainment on $T_n$.
\end{proof}

For pairwise disjoint finite sets of labels $T_j$ in these rows
we also have $\sum_j\nu_F(T_j)\le\delta_F(R)$, with the sum
interpreted as the supremum over finite subsums. Indeed nullity
is supermodular by submodularity of rank. Thus each finite sum is
bounded by the nullity of the union, to which
Theorem~\ref{thm:optimal} applies.

\begin{theorem}[Protecting specified rows]\label{thm:protect}
Let $R$ be any set of rows. There is a choice with no omissions on
$P\subseteq R$, at most one on each remaining row and independence
over $F$ if and only if
\[
                 |P\cap A|\le t_F(A)
             \qquad\text{for every finite }A\subseteq R .
\]
For finite $R$ the possible protected sets are the independent sets
of a matroid on $R$ with rank function
\[
            h(P)=\min_{P\subseteq A\subseteq R}t_F(A).
\]
For finite $R$, every feasible $P$ can be protected while attaining the minimum
number of omissions in Theorem~\ref{thm:optimal}.
\end{theorem}
\begin{proof}
Necessity follows by applying Theorem~\ref{thm:optimal} to $A$.
For sufficiency we give a direct deletion argument. For a finite
label set $U$, let $A(U)$ be the rows it meets, and
$D(U)=A(U)\setminus P$. The inequality in the statement and
Theorem~\ref{thm:optimal} imply
\[
          \nu_F(U)\le\delta_F(A(U))\le |D(U)|.
\]
Fix a finite label set $T$. We claim that just the inequalities
$\nu_F(U)\le |D(U)|$ for $U\subseteq T$ suffice on $T$.
Use induction on $|T|$. If $T$ is independent we are done.
Otherwise $D(T)$ is nonempty. Fix $i\in D(T)$.

Call $U\subseteq T$ tight if $\nu_F(U)=|D(U)|$. If $U,V$ are tight,
supermodularity of nullity gives
\[
 |D(U)|+|D(V)|
 \le \nu_F(U\cup V)+\nu_F(U\cap V)
 \le |D(U\cup V)|+|D(U\cap V)|
 \le |D(U)|+|D(V)|.
\]
The last inequality uses $D(U\cap V)\subseteq D(U)\cap D(V)$
and equality for unions. Thus $U\cap V$ is tight and meets every
unprotected row common to $U,V$. If some tight set meets row $i$,
choose a smallest such set. Its intersection with any other such set
must equal it. Choose one label $x$ in row $i$ of this smallest set.
If there are no such sets, take any label in row $i$ of $T$.

Delete $x$ and protect $i$ from now on. Every remaining subset meeting
$i$ had at least one unit of slack, so all the required inequalities
persist. This proves the claim by induction.
In the compact binary space of deletion choices impose the desired
conditions on each finite set of labels. They are closed and any
finite collection can be met by using its union as $T$. This gives
one choice on the whole array.

Suppose now that $R$ is finite. The function $\delta_F$ is
supermodular. Indeed take maximizing finite label sets for two row
sets and apply supermodularity of nullity to their union and
intersection, then use Theorem~\ref{thm:optimal} again. Hence $t_F$
is submodular. We can therefore test
feasibility of $P$ just on supersets, by requiring $|P|\le t_F(A)$
for all $A\supseteq P$. Indeed for any $A$ this would give
\[
 |P|\le t_F(A\cup P)\le t_F(A)+t_F(P\setminus A)
               \le t_F(A)+|P\setminus A|.
\]

For feasible $P$ choose an inclusion-maximal superset $A$ with $t_F(A)=|P|$.
Such sets exist because $P$ itself qualifies. Adding any $x\notin A$
to $P$ preserves feasibility. Otherwise there is a superset $B$ of
$P\cup\{x\}$ with $t_F(B)=|P|$. By submodularity and feasibility
applied to $A\cap B$ and $A\cup B$, both sets have the same value
$|P|$, contrary to maximality of $A$. If $Q$ is feasible and
$|Q|>|P|$, some $x\in Q$ lies outside $A$. This proves exchange.
Feasibility passes to subsets, so we have a matroid.

For any $P$, take a maximal independent subset $B$ of $P$.
Then $|B|\le t_F(A)$ for every $A\supseteq P$. The preceding
construction for $B$ gives a superset of $B$ with value $|B|$
which must contain $P$ by maximality of $B$. Thus the rank is $h(P)$.
Extend a feasible $P$ to a basis of this matroid. Protecting those
$h(R)=t_F(R)$ rows leaves at most $\delta_F(R)$ omissions.
\end{proof}

\paragraph{Two rows with crossed initial values.}\label{ex:cross}
The function $t_F$ need not be increasing. Take two rows
of algebraically independent real differences over $\Q$. Set each
initial value equal to the first difference of the other row.
Each row alone is independent, since any initial segment is an
invertible triangular transform of its initial value and the
successive differences. Thus $t_{\Q}$ is one on each singleton.
On both rows together it is zero, since the differences already
give both initial values. Each row must lose a label.

\paragraph{One row with no loss at any single time.}\label{ex:gap}
The rank losses on disjoint sets need not add up to the minimum
number of omissions. Take algebraically independent real numbers
$x,u_1,u_2,\ldots$ over $\Q$ and the row $x,2x,u_1,u_2,\ldots$.
The differences $-x,2x-u_1,u_1-u_2,\ldots$ are independent by an
invertible triangular change on each initial segment. Every entry
is transcendental. Yet the first two are dependent, and dropping
the second leaves an independent row.

\section{Finite rows over growing fields}\label{sec:stable}
We return to the products. Fix a finite set $R\subseteq I$, put
$s=|R|$, and write $K_R=k(M_d:d\in R)$. For a field
$k\subseteq C\subseteq E$ put
\[
 H_N=C L_{R,N},\qquad H_\infty=C(\Lambda),\qquad
 \tau_C(A)=\trdeg_{H_\infty} H_\infty(Y_{d,0}:d\in A)
 \quad(A\subseteq R).
\]
The field in this last definition stays fixed as $A$ varies.

\begin{corollary}\label{cor:minimum}
The minimum of $\sum_{d\in R}|D_d|$ in Theorem~\ref{thm:growing}
is $s-\tau_E(R)$.
\end{corollary}
\begin{proof}
At $N=1$ the logarithms must be independent after the omissions
over $F_{R,1}$. Theorem~\ref{thm:optimal} gives the lower bound,
since $F_{R,1}(Z_R)=E(\Lambda)$ by Lemma~\ref{lem:triangular}.
For attainment choose a basis of the initial logarithms over that
field and protect the corresponding rows in the construction of
Theorem~\ref{thm:growing}. It leaves at most $s-\tau_E(R)$ omissions
while meeting every threshold.
\end{proof}

\begin{corollary}[Bounds for the total deficit]\label{cor:sharp}
For the $s$ rows in $R$ and any finite $T\subseteq\N$, the bound in
Corollary~\ref{cor:time} can be sharpened to
\[
                 \sum_{r\in T}(2s-h_r)\le s-t_{K_R}(R).
\]
The same bound holds if row $d$ is sampled at time $u_d(r)$ for
any injections $u_d\colon\N\to\N$. With $u_d(r)=r$, at most
$\lfloor(s-t_{K_R}(R))/j\rfloor$ indices $r$ have $2s-h_r\ge j$
for any positive integer $j$.

For $R\ne\varnothing$, put $N_r=(\min R)5^{\max(r-1,0)}$ and
$h'_r=\trdeg_{L_{R,N_r}} L_{R,N_r}(X_{d,r},Y_{d,r}:d\in R)$.
Then
\[
                 \sum_{r\in T}(2s-h'_r)\le s-\tau_{K_R}(R).
\]
In either bound we may replace $K_R$ on the right by any field
$C$ with $K_R\subseteq C\subseteq E$. Enlarging $C$ can only
decrease the initial ranks and hence weaken the bounds.
\end{corollary}
\begin{proof}
At any choice of times, the $s$ products generate $K_R$ over $k$,
since each is a nonzero algebraic multiple of its representative.
They contribute $s$ to the rank. Thus the deficit for this sample
is the nullity over $K_R$ of its logarithms. The injections give
pairwise disjoint samples, so the sum bound follows from
Theorem~\ref{thm:optimal} and the paragraph after its proof.
Here we use independence of the differences over $K_R$ by
Lemma~\ref{lem:diff}. For the frequency bound each counted time
contributes at least $j$.

For the second, make the ordered choices over $C L_{R,1}$,
protecting a basis of the initial logarithms over $C(\Lambda)$.
At time $r$ all rows meet the threshold $N_r$. The retained
logarithms are independent over $K_R L_{R,N_r}$, while the $s$
representatives are independent over $L_{R,N_r}$. Hence $2s-h'_r$
is at most the number of omissions at time $r$, and these sum to
at most $s-\tau_C(R)$. Finally, any initial set independent
over a larger base field remains so over a smaller one.
\end{proof}

The last result describes the rank of an arbitrary finite selection
of logarithms, without making any omissions. For a finite
$S\subseteq R\times\N$ let $Y_S$ be the corresponding family. Put
\[
 S^+=\{(d,r)\in S:d5^r\ge5N\},\qquad
 S^-=S\setminus S^+,\qquad A^-=\{d:(d,r)\in S^-\text{ for some }r\}.
\]
\begin{theorem}[Stabilization]\label{thm:stable}
There is an $N_0$ depending only on $R$ and $C$ such that for every
$N\ge N_0$ and every finite $S\subseteq R\times\N$,
\[
                 \trdeg_{H_N}H_N(Y_S)=|S^+|+\tau_C(A^-).
\]
For $C=K_R$ we also have
\[
 \trdeg_{L_{R,N}} L_{R,N}(M_d:d\in R,\ Y_S)
   =s+|S^+|+\tau_{K_R}(A^-).
\]
\end{theorem}
\begin{proof}
The fields $H_N$ increase to $H_\infty$. Fix $d\in R$ and
$A\subseteq R$. If $Y_{d,0}$ is algebraic over $H_\infty(Y_{e,0}:e\in A)$,
a nonzero polynomial witnessing this has all its coefficients in
$H_N(Y_{e,0}:e\in A)$ for some $N$.
Transcendence over the larger field persists over the smaller fields.
There are only finitely many such tests. Thus beyond one threshold
the algebraic matroids on the initial values over $H_N$ and
$H_\infty$ coincide. Enlarge the threshold so that $d<N$ for every
$d\in R$.

By Lemma~\ref{lem:triangular}, the $z_m$ with $m\in J_R$ and $m\ge N$
are independent over $H_N$. They belong to $H_\infty$, so they
are jointly independent over $H_N$ with a basis of the initial
values over $H_\infty$. By stabilization this is also a basis over
$H_N$. The remaining initial values are algebraic over the basis.
Thus the indicated differences remain independent over
$W=H_N(Y_{d,0}:d\in R)$.

Every vertex in $S^-$ is a translate of its initial value by an
element of $H_N$, since all preceding differences in the row have
number less than $N$. Hence these vertices have rank $\tau_C(A^-)$.
Every vertex in $S^+$ has positive time and is the right endpoint
of an edge numbered at least $N$, including equality at $5N$ in
the definition of $S^+$. These right endpoints are independent
over $W$. Indeed, take one of greatest time in a finite family
and withhold the difference on its incoming edge. Its predecessor
and all other vertices of the family can be expressed from $W$
and the remaining differences by the recurrence. The withheld
difference is transcendental over this field, so the chosen vertex
is transcendental over the others. Induction gives independence.
Adding the two ranks proves the first equality. For the second,
adjoin the $s$ independent representatives first and use additivity
of transcendence degree in the resulting tower.
\end{proof}

These identities leave the ranks of the initial logarithms undetermined.
The stabilization threshold is independent of $S$, but the proof
gives no effective bound for it.

\section{Limits of the conclusions}\label{sec:limits}
\paragraph{Why an initial time remains open.}\label{par:initial}
For any algebraically independent family $(z_r)_{r\ge0}$, the recurrence
$y_0=0$, $y_{r+1}=y_r-z_r$ has independent differences and an
algebraic first entry. The failure persists under absolute convergence
of the differences and a zero limit of the sequence.

Indeed choose a countable family of distinct elements in a
transcendence basis of $\R$ over $\Q$. The basis is infinite because an
algebraic extension of a field generated by finitely many elements over
$\Q$ is countable. By multiplying each chosen element by a suitable
nonzero rational number we obtain independent real numbers
$0<u_j<2^{-j}$ for $j\ge1$. Set $y_0=0$ and $y_j=u_j$ for $j\ge1$.
On each initial segment the change to the differences $y_i-y_{i+1}$
is invertible over $\Q$, with inverse given by negative partial sums.
The differences are thus algebraically independent over $\Q$, hence
over $k$ after embedding in $\C$ and extending algebraic scalars.
They are absolutely summable and telescope to zero. This example
addresses the abstract inference only. The independence of
$(M_1,\log M_1)$ remains unresolved here.
\paragraph{Verification.}
The accompanying \href{https://github.com/ixixi/rounded-power-logarithmic-tails}
{Lean sources} prove Theorems~\ref{thm:joint}
and~\ref{thm:growing} in \texttt{TailProof.\allowbreak joint} and
\texttt{TailProof.\allowbreak orderedJoint}, respectively.
The file \texttt{checks/Claims.tsv} links the paper's statements to
their Lean declarations.
We use the companion library at commit
\href{https://github.com/ixixi/relative-subspace-approximation/tree/b9f4c05f2dde1e3bb515c48ed661be3f3c16e280}{\texttt{b9f4c05f2dde}}
for \texttt{OrbitProof.\allowbreak periodSeparation} and for the port of the Lean
sources in \cite{Per,Log}. OpenAI Codex developed the Lean proofs and assisted with
the mathematical arguments and the English manuscript.

\end{document}